\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Sharp mixing bounds for simple random walk on Ramanujan graphs},pdfauthor={Mack Grenfell},pdfsubject={Random walks, Ramanujan graphs and mixing times},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\nn}[1]{\lVert#1\rVert}
\newcommand{\eps}{\varepsilon}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Sharp mixing bounds for simple random\\walk on Ramanujan graphs\par}
\vspace{10pt}
{\large Mack Grenfell\hfill{\normalsize Version 1.1\enspace$\cdot$\enspace 30 December 2026}}\par
\vspace{12pt}
\small\textbf{Abstract.}
How late can a simple random walk on a Ramanujan graph mix? For every fixed degree we determine the worst-case $L^p$ mixing time to bounded additive error, uniformly for $p$ bounded away from one, up to infinity. One sequence of bipartite graphs attains all the bounds. The second term changes on the scale $p-2\asymp1/\sqrt{\log n}$ above two. For $p\ge2$ we also locate the transition from any given vertex using a ball of radius $O(\sqrt{\log n\,\log\log n})$. We give a geometric profile along each parity and a lower bound attained when the ball is a tree.\par
\endgroup
\section{The mixing time}
Fix $q\ge2$ integral. Let $G$ be a finite connected simple $(q+1)$-regular graph with $n$ vertices. Assume all adjacency eigenvalues other than $\pm(q+1)$ belong to $[-2\sqrt q,2\sqrt q]$. Write $P=A/(q+1)$ for the simple random walk matrix and put
\[
 \rho=\frac{2\sqrt q}{q+1},\qquad L=\log n,\qquad
 B_p(u)=\min\{\sqrt u,1+1/(p-2)\}\quad (u\ge1).
\]
Here $B_2(u)=\sqrt u$, $B_\infty(u)=1$ and logs are natural unless indicated.

From $x$ compare the walk at step $t$ with the uniform law $\pi_{x,t}$ on all vertices, or in a bipartite graph on the side prescribed by $x$ and $t$. On this set write
\[
 D_p(x,t)=\nn{P^t(x,\cdot)/\pi_{x,t}-1}_{L^p(\pi_{x,t})}.
\]
Let $t_p(\eps)$ be the first time $\max_x D_p(x,t)\le\eps$.
\begin{theorem}\label{main}
For fixed $\eps>0$, uniformly for $2\le p\le\infty$,
\[
 t_p(\eps)\ \le\
 \frac{(1-1/p)L-\tfrac12\log L+\tfrac1p\log B_p(L)}{\log(1/\rho)}
 +O_{q,\eps}(1).
\]
On every such graph with two distinct vertices having the same neighbourhood, the reverse bound holds to the same precision. For each $q$ there are arbitrarily large bipartite examples.
\end{theorem}
\noindent
Thus the numerator at $p=2$ is $\frac12L-\frac14\log L$. For fixed $p>2$ it is $(1-1/p)L-\frac12\log L+O_p(1)$. The formula also covers $p$ varying with $n$.
\topic{Comparison}
Lubetzky and Peres \cite[Proposition~6]{lp} obtained the leading term up to $O(\log\log n)$ for fixed $p\ge2$ on non-bipartite Ramanujan graphs. Our upper bound applies in that setting too. The examples establishing sharpness here use the bipartite case with the indicated reference measure. For an individual start, Theorem~\ref{profile} gives a local formula and Theorem~\ref{treethm} gives a different, universal lower bound. Theorem~\ref{belowthm} extends the worst-case result uniformly through $p=2$ from below.

\newpage
\begin{theorem}\label{local}
Fix $C>0$. Uniformly for $1\le t\le C\log n$ and $2\le p\le\infty$, for sufficiently large $n$,
\[
 D_p(x,t)\ll_{q,C} n^{1-1/p}\rho^t t^{-1/2}B_p(t)^{1/p}.
\]
The reverse inequality up to a constant holds if $x$ has a distinct vertex with the same neighbourhood.
\end{theorem}
\begin{proof}[Deduction of Theorem~\ref{main}]
The reference law evolves by $P$ and the density at the next step is the conditional expectation of the previous density given the new position under the reference chain. Thus all distances are nonincreasing. At either integer nearest the displayed centre in Theorem~\ref{main} the expression on the right in Theorem~\ref{local} is comparable to one. Indeed $t\asymp_q L$ and $B_p(t)\asymp_q B_p(L)$ uniformly. Moving a fixed number $h$ of steps either way multiplies that expression by $\rho^{\pm h}(1+o(1))$, uniformly in $p$. Take $h$ sufficiently large in terms of $q,\eps$. The finitely many smaller graphs mix geometrically in $L^\infty$ by the spectral hypothesis, hence uniformly in $p$. See Section~\ref{lift} for the examples.
\end{proof}

\section{A bound between two specified vertices}\label{short}
Write $M_s(x,y)$ for the number of walks of length $s$ from $x$ to $y$ without an immediate reversal, allowing self-intersections. Take $M_0=I$ and put $W_s=q^{-s/2}M_s$. All vector norms below are for counting measure. Put
\[
 R=\lfloor\tfrac14\log_q n\rfloor,\qquad J=\lfloor R/4\rfloor .
\]
We may take $R$ sufficiently large in terms of $q$.
\begin{lemma}\label{entry}
For $0\le s\le J$ and all $x,y$ one has $W_s(x,y)\ll_q 1$.
\end{lemma}
\begin{proof}
Take the induced ball $B$ of radius $R$ about $x$. Its adjacency matrix has largest eigenvalue at most
\[
 2\sqrt q+(q+1)|B|/n < \lambda:=\sqrt q(2+R^{-3}).
\]
Indeed extend a unit vector by zero and bound its squared constant component by $|B|/n$. The possible negative trivial eigenvalue only decreases the quadratic form, and $|B|\ll_q q^R$. By Perron--Frobenius there is a strictly positive $f$ on $B$ with $A_B f\le\lambda f$.

\topic{Ratios along edges}
Set $a=(1-6/R)/\sqrt q$ and $b=1/a$. If $uv$ is an oriented edge with $v$ at distance at most $\lfloor R/2\rfloor$ from $x$, then
\begin{equation}\label{ratio}
 g(u,v):=f(v)-af(u)\ge0 .
\end{equation}
In fact $f(v)/f(u)\ge u_r/\sqrt q$, where $r=\lfloor R/2\rfloor$, $u_0=0$ and
\[
 u_{i+1}=(2+R^{-3}-u_i)^{-1}.
\]
Indeed $f(v)/f(u)\ge u_i/\sqrt q$ whenever $v$ is within $R-i$ of $x$. This holds for $i=0$. For $v$ within $R-i-1$ all $q$ forward neighbours satisfy the previous bound. Hence $f(u)\le(\lambda-\sqrt q\,u_i) f(v)$, giving the induction step. With $R^{-3}$ replaced by zero the iterates are $i/(i+1)$. Both maps preserve $[0,1]$, are $1$-Lipschitz there and differ there by at most $R^{-3}$. Thus $u_r\ge r/(r+1)-rR^{-3}\ge1-6/R$.

\topic{Counting the middle of a path}
For all $v$ in the interior, using $\lambda\le qa+b$ for large $R$,
\[
 \sum_{w\sim v,\ w\ne u} g(v,w)
 \le(\lambda-qa) f(v)-f(u)\le b g(u,v).
\]
Call the arrival $uv$ good if $g(u,v)\ge f(v)/20$. At any $v$ within distance $\lfloor R/2\rfloor-1$ of $x$ at most one neighbour gives a bad arrival. Otherwise the neighbour sum divided by $f(v)$ would exceed
$2(19/20)b+(q-1)a>\lambda$, by \eqref{ratio} for the other neighbours and $q\ge2$.

Consider walks of length $m\ge1$ without reversal between specified $z,w$ for which the last arrival is good in both directions. Suppose the radius-$m$ balls about $z,w$ lie within distance $\lfloor R/2\rfloor$ of $x$. Over paths from $z$ the sum of the last $g$ is at most $\lambda b^{m-1}f(z)$, starting with the neighbour sum. All final heads lie within $\lfloor R/2\rfloor$ of $x$, so by \eqref{ratio} the number in question is at most $20\lambda b^{m-1}f(z)/f(w)$. Reversal gives the reciprocal ratio. Taking the smaller bound gives $O_q(b^m)$.

\topic{Removing the ends}
Assume $\operatorname{dist}(x,y)\le s$, since otherwise there is nothing to count. From a walk $v_0,\ldots,v_s$ strip its initial edge while the arrival $v_1v_0$ is bad, renumbering until the next is good or the walk is empty. Then strip bad arrivals at the other end in the forward direction. For specified lengths $i,j$ removed, both pieces are forced by their outer endpoints since all tests are within $s\le\lfloor R/2\rfloor-1$ of $x$. The middle has good arrivals in both directions or has length zero. Its initial point is within $i$ of $x$ and its terminal point within $s-j$ of $x$, so both balls of radius $s-i-j$ lie within $2s$ of $x$. The count is therefore at most
\[
 C_q\sum_{i+j\le s} b^{s-i-j}\ll_q b^s\ll_q q^{s/2},
\]
since $s\le R/4$. This proves the lemma.
\end{proof}
\section{How much of a row fits on a small set?}
\begin{lemma}\label{mass}
For any $m$-element set $S$ of vertices with $m\ge1$, and $0\le s\le J$,
\[
 \sum_{y\in S}W_s(x,y)^2\ll_q 1+\log m .
\]
In particular, uniformly for $2\le p\le\infty$,
\begin{equation}\label{row}
 \nn{W_s(x,\cdot)}_p\ll_q \min\{s+1,1+1/(p-2)\}^{1/p}.
\end{equation}
\end{lemma}
\begin{proof}
Count ordered pairs of walks from $x$ with common endpoint in $S$, both of length $s$ and without reversal. Let $h$ be the length of their longest common final segment. Remove it and follow the first remaining walk out and the second backwards. The resulting closed walk has no immediate reversal, since the last incoming edges were different. We allow the last and first steps to be each other's reverses. An identical pair gives the empty closed walk.

The proof of Lemma~\ref{entry} also gives $M_{2i}(x,x)\ll_q q^i$ for $i\le J$. Indeed both outer ends are now $x$, so after stripping, each middle endpoint distance from $x$ plus the remaining length is at most $2i\le R/2$. The removed pieces never reach beyond $2i$ and only test arrivals at distances at most $2i-1$. Thus the closed walk has $O_q(q^{s-h})$ choices. Its midpoint fixes the start of the common tail, which has $O_q(\min\{q^h,m q^{h/2}\})$ choices by counting all continuations or applying Lemma~\ref{entry} separately to each endpoint. This also covers $h=s$. Division by $q^s$ gives the bound
\[
 C_q\sum_{h=0}^s\min\{1,mq^{-h/2}\}\ll_q 1+\log m .
\]

Order the row squares decreasingly as $z_i$. There are at most $N=2q^s$ nonzero terms, and every partial sum up to $N$ is bounded by the corresponding partial sum of $C_q/i$ for suitable $C_q$. By weak majorization, for $a\ge1$,
$\sum z_i^a\le\sum_{i=1}^N(C_q/i)^a$.
Indeed the partial sum bound gives the same comparison for $\sum(z_i-u)_+$ by maximising over prefix lengths. For $a>1$ integrate against $a(a-1)u^{a-2}\,du$ on $(0,\infty)$. Apply this with $a=p/2$ and use the integral bound on the sum of $i^{-p/2}$. Taking the $p$-th root leaves $C_q^{1/2}$. For $p=\infty$ use Lemma~\ref{entry}.
\end{proof}

\section{From paths to the ordinary walk}
Let $U_j$ be the Chebyshev polynomial with $U_j(\cos\theta)=\sin((j+1)\theta)/\sin\theta$, extended by continuity, and write $U_j$ also for its evaluation at $A/(2\sqrt q)$. The recurrences give
\begin{equation}\label{exp}
 U_j=\sum_{0\le i\le j/2} q^{-i} W_{j-2i},\qquad
 \rho^{-t}P^t=\sum_{j=0}^t a_{t,j}U_j .
\end{equation}
For the first identity, see Nestoridi and Sarnak \cite[Lemma~4.1]{ns}. Indeed $M_1=A$, $M_2=A^2-(q+1)I$ and $M_{s+1}=AM_s-qM_{s-1}$ for $s\ge2$ by removing reversing steps. For the second, put
\[
 b_{t,j}=2^{-t}\binom{t}{(t-j)/2},\qquad a_{t,j}=b_{t,j}-b_{t,j+2}
\]
with a zero binomial outside integral indices $0,\ldots,t$. Multiply the cosine power expansion by $\sin\theta$ and collect sines. The coefficients $a_{t,j}$ are nonnegative for $j\ge0$. Telescoping and evaluation at $1$ give, respectively,
\begin{equation}\label{mom}
 \sum_{j=0}^t a_{t,j}\asymp t^{-1/2},\qquad
 \sum_{j=0}^t (j+1)a_{t,j}=1 .
\end{equation}

\topic{Truncation before centering}
For a related truncation to estimate returns on vertex-transitive graphs with logarithmic girth, see Benjamini \cite[Lemma~6]{ben}. Let $E$ be orthogonal projection onto the constant and, when present, alternating eigenvectors. Put $S_t=\sum_{0\le j\le \min(J,t)}a_{t,j}U_j$. We claim that, in counting norm and uniformly for $1\le t\le C\log n$,
\begin{equation}\label{approx}
 \nn{\rho^{-t}(P^t(x,\cdot)-\pi_{x,t})-S_t(x,\cdot)}_p=o(t^{-1/2})
 \qquad(2\le p\le\infty).
\end{equation}
Indeed $P^t E$ has rows $\pi_{x,t}$. On the complementary space $U_j$ has operator norm at most $j+1$. Thus the long part there has row $p$-norm bounded by its row $2$-norm and hence by
$\sum_{j>J} (j+1)a_{t,j}\le(t+1)\exp(-J^2/(2t))$
by the fair coin tail bound, with the sum zero for $t\le J$. For the short part, $\nn{E(x,\cdot)}_2\le\sqrt{2/n}$ and the two trivial multipliers of $U_j$ have modulus $O_q(q^{j/2})$ by \eqref{exp} and the row sums of $M_s$. Thus the discarded short projection costs $O_q(q^{J/2}/\sqrt n)$. Since $J^2/t\gg_{q,C}\log n$, both errors are $O_{q,C}(n^{-c})$ for some $c=c(q,C)>0$.

\topic{Upper bound}
By \eqref{exp}, $U_j$ satisfies \eqref{row} with $s=j$ up to a constant for $j\le J$. For finite $p$ the triangle inequality, concavity of the $1/p$ power and $\sum a_{t,j}\min\{j+1,K\}\le\min\{1,K\sum a_{t,j}\}$ by \eqref{mom} give
\[
 \nn{S_t(x,\cdot)}_p
 \ll_q \Big(\sum a_{t,j}\Big)^{1-1/p}
 \Big(\sum a_{t,j}\min\{j+1,1+1/(p-2)\}\Big)^{1/p}
 \ll_q t^{-1/2}B_p(t)^{1/p}.
\]
For $p=\infty$ use the first sum alone. To recover $D_p$ after \eqref{approx}, multiply by $\rho^t$ and by the size of the reference set to the power $1-1/p$. This proves the upper bound in Theorem~\ref{local}.

\topic{Mass from different exit times}
Let $x,x'$ have the same neighbourhood. They span with it a copy $H$ of $K_{2,q+1}$, possibly with additional ambient edges among their neighbours. Call use of an edge outside this copy an exit. Since all edges at $x,x^\prime$ belong to $H$, only the large side allows exits. A non-backtracking walk started at $x$ can first exit at step $2i$, $i\ge1$, with probability $(q-1)q^{-i}$. Each visit to the large side offers $q$ choices of which only one stays in the copy.

For $k$ of the parity of $t$, $0\le k\le\sqrt t$, and each $k+2\le j\le\min(J,t)$ of this parity, keep from $W_j(x,\cdot)$ the paths first exiting at $j-k$. They have total mass
\[
 q^{-j/2}(q+1)q^{j-1}(q-1)q^{-(j-k)/2}
 =\frac{q^2-1}q\,q^{k/2}.
\]
For fixed $k$ all these paths, whatever $j$, end in a set of size at most $(q+1)(q-1)q^k$, by counting the exit edge and the subsequent $k$ steps. This count allows re-entry.

Weight the retained rows by $a_{t,j}$ and sum over $j$ to give a row $F_k$. For $16\le t\le C\log n$ and large $n$, $\sqrt t+2\le\min(J,t)$ and the coefficient sum is at least $c/\sqrt t$ uniformly in $k$. Indeed it telescopes from $b_{t,k+2}\gg t^{-1/2}$ by Stirling's formula, losing at most the exponentially small tail beyond $J$. Therefore
\[
 \nn{F_k}_p\gg_q t^{-1/2}q^{k(1/p-1/2)}
\]
by H\"older. The rows have nonnegative entries and $\sum_k F_k\le S_t(x,\cdot)$ entrywise, by \eqref{exp} and disjoint first exits for a given $j$. Even if endpoint sets overlap, $\nn{\sum_k F_k}_p^p\ge\sum_k\nn{F_k}_p^p$ for finite $p$. Thus
\[
 \nn{S_t(x,\cdot)}_p\gg_q
 t^{-1/2}\Big(\sum_{\substack{0\le k\le\sqrt t\\k\equiv t\ (2)}}
 q^{-k(p-2)/2}\Big)^{1/p}
 \gg_q t^{-1/2} B_p(t)^{1/p}.
\]
The first term after taking the root is at least $q^{-1/2}$. Subsequent terms inside the sum have ratio $q^{-(p-2)}$, so the first $\gg_q B_p(t)$ terms are within a constant factor of the first. For $p=\infty$ use only the first layer. Bounded $t$ follows from the positive term $a_{t,t} W_t$, which has an entry at least $2^{-t}q^{-t/2}$ for $J\ge t$. Applying \eqref{approx} now proves Theorem~\ref{local}.\hfill$\square$

\section{Keeping two vertices with the same neighbours}\label{lift}
Start with $K_{q+1,q+1}$ and mark two vertices on the same side, so $H=K_{2,q+1}$ is induced. We show that one can take a Ramanujan $2$-lift retaining such a pair, and iterate. We compare matching polynomials on the marked subgraph.

Sign the edges of $H$ positively and the other edges independently with fair signs. Write $\mu_D(z)$ for the matching polynomial of a graph $D$, with each matching contributing $(-1)$ per matched edge and a factor $z$ per unmatched vertex. In the determinant expansion of the signed adjacency characteristic polynomial, a permutation cycle of length at least three survives expectation only if contained in $H$. These cycles have length four, any two meet, and each contributes a minus sign per orientation. Thus the expectation is
\[
 p(z)=\mu_G(z)-2\sum_{C\subset H}\mu_{G-V(C)}(z),
\]
where the sum counts unoriented four-cycles once.

Fix $z>2\sqrt q$. On any induced subgraph $D$ of $G$ let $r(D,v)=\mu_{D-v}(z)/\mu_D(z)$. Splitting matchings according to the edge at $v$ gives
\[
 r(D,v)=\Big(z-\sum_{w\sim_D v}r(D-v,w)\Big)^{-1}.
\]
By induction all the polynomials are positive and $r(D,v)<1/\sqrt q$ whenever the degree of $v$ in $D$ is at most $q$. Indeed the summands obey this bound since $v$ was removed. This gives a denominator greater than $\sqrt q$ for degree at most $q$ and positive even at degree $q+1$, starting from $\mu_\varnothing=1$.

On $H$ use unmatched weights $z$ at the two marked vertices and $y=z-(q-1)/\sqrt q$ at their neighbours. Let $\nu$ and $r_H$ denote the weighted polynomials and ratios on induced subsets with weights unchanged. The same positivity induction works since the subtracted amount at a vertex is exactly $(q+1-\deg_H v)/\sqrt q$. In particular a vertex that has lost a neighbour in $H$ has ratio less than $1/\sqrt q$. For $D\subseteq V(H)$ and $v\in V(H)\setminus D$ we have
\[
 r(G-D,v)\le r_H(H-D,v).
\]
Induct on $|V(H)\setminus D|$ in the recursion. Each outside term costs at most $1/\sqrt q$, already allowed for in the weights. Each inside term is bounded by induction.

Multiplying the four successive deletion ratios gives
\[
 \frac{\mu_{G-V(C)}(z)}{\mu_G(z)}
 \le \frac{y^{q-1}}{\nu_H}
 =\frac1{(zy)^2-2(q+1)zy+q(q+1)}
 <\frac1{q(q+1)}.
\]
Here $H$ has $2(q+1)$ edges and $q(q+1)$ two-edge matchings, and $zy>2(q+1)$. Twice the number of cycles is $q(q+1)$, so $p(z)>0$ throughout $z>2\sqrt q$.

Order the fixed edges first. The interlacing family of Marcus, Spielman and Srivastava \cite[Theorems 4.4 and 5.2]{mss} restricted to this prefix gives a completion whose largest signed eigenvalue is at most the largest root of $p$, hence at most $2\sqrt q$. Bipartiteness supplies the opposite bound. In the lift, positive edges stay in each sheet and negative edges cross sheets. The even and odd subspaces under sheet interchange give the old and signed spectra. In particular $q+1$ remains simple, so the lift is connected. It is simple and bipartite and retains a copy of $H$ in each sheet, using all edges at the marked vertices. This proves the construction.\hfill$\square$

\section{The mixing time from one vertex}\label{onevertex}
The worst-case formula need not locate the transition on a particular graph. We give a local rule for that purpose. Put $N=n$ in the non-bipartite case and $N=n/2$ otherwise. In this section and the next, $2\le p\le\infty$. Write $t_{p,x}(\eps)$ for the first time $D_p(x,t)\le\eps$.

\begin{theorem}\label{profile}
Let $m$ be the nearest even integer to $(1-1/p)L/\log(1/\rho)$, breaking ties downwards. Define
\[
 d_m=\lceil 6\sqrt{m\log m}\rceil,\quad
 H_m(x,\cdot)=\sum_{0\le j\le d_m} a_{m,j} U_j(x,\cdot),\quad
 A_m(x)=N^{1-1/p}\rho^m\nn{H_m(x,\cdot)}_p
\]
for sufficiently large $n$, using counting measure. Uniformly over $x,p$,
\[
 t_{p,x}(\eps)=m+\frac{\log A_m(x)}{\log(1/\rho)}+O_{q,\eps}(1).
\]
For worst-start mixing take $\max_x A_m(x)$. More precisely, for $t\asymp_q L$ and any fixed $C_0$, uniformly over $x,p$ and integers $|h|\le C_0\log t$,
\[
 D_p(x,t+2h)=(1+o(1))\,\rho^{2h} D_p(x,t).
\]
\end{theorem}

For fixed finite $p>1$, bounded windows already follow from Chen and Saloff-Coste \cite[Theorem~3.3]{chen}, and for worst-start $p=\infty$ from their Theorem~5.4. On a bipartite graph apply these results to $P^2$ on each side. Our formula locates the window and gives a ratio uniform in $p\ge2$.

The row $H_m$ needs only the ball of radius $d_m$ about $x$, by \eqref{exp}. Thus two starts with the same rooted ball, $n$ and bipartiteness have mixing times within bounded distance. The ratio keeps the parity fixed even on a non-bipartite graph.

\begin{proof}
Take a common cutoff $d_t$ for $t$ and $t'=t+2h$. Retain $j\le d_t$ at both times, writing $H_{t'|t}$ for the resulting row at $t'$. Exactly as in \eqref{approx}, the counting $p$-norm error in replacing $\rho^{-t'}(P^{t'}(x,\cdot)-\pi_{x,t'})$ by $H_{t'|t}$ is at most
\[
 (t'+1)e^{-d_t^2/(2t')}+O_q(q^{d_t/2}/\sqrt n)=O(t^{-15}).
\]
With $h=0$ the retained row has norm at least $c_q t^{-3/2}$, from $j=0$ or $1$ according to parity and
\[
 a_{t,j}=\frac{2(j+1)}{t+j+2}\,b_{t,j}.
\]
On that parity, uniformly for $j\le d_t$,
\[
 \frac{a_{t+2,j}}{a_{t,j}}=\frac{(t+1)(t+2)}{(t+2-j)(t+4+j)}
 =1+O((\log t)/t).
\]
Iterating in either direction costs a relative $O_{C_0}((\log t)^2/t)$. Positivity of every row $U_j(x,\cdot)$ gives the same comparison entrywise for the two sums. Taking norms and restoring the factors $N^{1-1/p}\rho^{t'}$ proves the ratio.

At $t=m$, $A_m(x)$ lies between $c_q m^{-3/2}$ and a constant by the lower estimate just given and Theorem~\ref{local}. Thus the required shift is $O_q(\log m)$. Take even shifts bracketing the proposed centre by sufficiently many steps in terms of $q,\eps$, and use monotonicity. The same argument works after maximizing over starts.
\end{proof}

\section{The other extreme}\label{treemin}
Projecting the walk from the regular tree can only increase its uncentered counting norm. This is the comparison used in \cite[Claim~2.4 and (2.14)]{lp}. Here we apply it to the positive short expansion, where centering has already been accounted for. Retaining a range of spheres is important when $p$ is close to two.

\begin{theorem}\label{treethm}
For $t\asymp_q L$, uniformly over $x,p$,
\[
 D_p(x,t)\gg_q N^{1-1/p}\rho^t t^{-3/2}B_p(t)^{1+1/p}.
\]
There is a matching upper estimate if the ball of radius $d_t$ about $x$ is a tree. Consequently
\[
 t_{p,x}(\eps)\ge
 \frac{(1-1/p)L-\tfrac32\log L+(1+1/p)\log B_p(L)}{\log(1/\rho)}
 -O_{q,\eps}(1),
\]
with equality up to bounded error if the ball of radius $d_m$ about $x$ is a tree.
\end{theorem}

For example, at $p=2$ the correction in the numerator is $-\tfrac34\log L$ for such starts and $-\tfrac14\log L$ at a twin. For fixed $p>2$ these become $-\tfrac32\log L$ and $-\tfrac12\log L$ up to bounded terms.

\begin{proof}
Lift the truncated row $H_t$ to the rooted $(q+1)$-regular tree using \eqref{exp}. Each vertex at distance $r$ in the tree represents one non-backtracking path of length $r$ from $x$. The row on $G$ adds together entries having the same endpoint. This preserves or increases the norm, with equality for a tree ball. The entry per tree vertex at distance $r\le d_t$ is
\[
 u_r=q^{-r/2}\sum_{i\ge0:\ r+2i\le d_t}q^{-i}a_{t,r+2i}.
\]
It vanishes for the wrong parity. For $r\equiv t\bmod 2$, Stirling's formula gives
\[
 u_r\ll_q q^{-r/2}(r+1)t^{-3/2}e^{-c r^2/t},
\]
with a matching lower estimate for $r\le\sqrt t$ by keeping $i=0$. Indeed $b_{t,j}\ll t^{-1/2}e^{-c j^2/t}$ throughout the truncated range and $b_{t,j}\gg t^{-1/2}$ up to $\sqrt t$ on the right parity.

The sphere sizes are comparable to $q^r$. Put $B=B_p(t)$. After removing $t^{-3/2}$ the contribution of a sphere to the norm is bounded by a constant times
\[
 (r+1)\exp\{-c r^2/t-(1/2-1/p)r\log q\}
 \ll_q B e^{-c_q r/B}.
\]
Indeed $B^{-1}$ is comparable to $\max(t^{-1/2},1/2-1/p)$. The last exponential has $\ell^p$ norm $O_q(B^{1/p})$. Conversely, for $B\ge8$ there are $\gg B$ admissible radii between $B/2$ and $B$, each contributing $\gg_q B$ before summation in $\ell^p$. For smaller $B$ use the first admissible radius. The same argument with maxima covers $p=\infty$.

The error estimate in Theorem~\ref{profile} is negligible even compared with $t^{-3/2}$. This proves the distance bounds. Apply the formula there at $m$, where $m\asymp_q L$ and $B_p(m)\asymp_q B_p(L)$, to obtain the assertion about time.
\end{proof}

\section{Approaching two from below}\label{below}
For fixed $1<p<2$ the mixing time to bounded error is given in \cite{mix}. We give a uniform upper bound and matching examples up to and including two. Call distinct vertices with the same open neighbourhood twins. Fix $0<\eta<1$ and set
\[
 1+\eta\le p\le 2,\quad \alpha=1-1/p,\quad T=\tfrac12\log q,\quad
 \theta=(1/p-1/2)\log q,\quad \lambda=\log\frac{\cosh T}{\cosh\theta}.
\]
Here $\rho=1/\cosh T$ and $0\le\theta\le T-c_{q,\eta}$ for some $c_{q,\eta}>0$.

\begin{theorem}\label{belowthm}
Throughout this range,
\[
 t_p(\eps)\le \frac{\alpha L-\tfrac12\alpha\log L}{\lambda}
 +O_{q,\eta,\eps}(1).
\]
The reverse bound to the same precision holds on graphs with twins. More precisely, for $1\le t\le C\log n$ one has
\[
 D_p(x,t)\ll_{q,C,\eta} N^\alpha e^{-\lambda t}t^{-\alpha/2}.
\]
At a twin the reverse estimate holds up to $t\le\alpha L/\lambda+c'_{q,\eta} L$ for some $c'_{q,\eta}>0$ and sufficiently large $n$.
\end{theorem}

\begin{proof}
We retain $E$ from Section~4. All implicit constants below can depend on $q,C,\eta$. Set
\[
 V_j=(U_j(I-E))(x,\cdot),\qquad Z=\rho^{-t}(P^t(x,\cdot)-\pi_{x,t})
 =\sum_{j=0}^t a_{t,j}V_j .
\]

\newpage
\topic{Control outside balls}
For $j\le J$, $\nn{V_j}_2\ll\sqrt{j+1}$ by \eqref{row} and \eqref{exp}. For $1\le h\le j/2$ use the identity
\[
 U_j-U_{j-2h}=2T_{j-h+1}U_{h-1},
\]
where $T_s(\cos u)=\cos(su)$ and the same matrix argument is understood. The identity follows by subtracting sines. On the complement of $E$ the first-kind polynomial has norm at most one. Therefore $\nn{V_j-V_{j-2h}}_2\ll\sqrt h$ for $h\le J$. For $j\le C\log n$ split longer differences into a bounded number of such steps and apply Cauchy--Schwarz. Comparing to $V_0$ or $V_1$ also gives $\nn{V_j}_2\ll\sqrt{j+1}$ over the full range.

On $S_l=\{y:\operatorname{dist}(x,y)\ge l\}$ for $0\le l\le\log_q n$ this implies
\[
 \nn{V_j}_{\ell^2(S_l)}\ll
 \begin{cases}
 q^{(j-l)/2},& j<l,\\
 \sqrt{j-l+2},&j\ge l .
 \end{cases}
\]
Indeed for $j<l$ only the projection survives there, of norm $O_q(q^{j/2}/\sqrt n)$. For $j\ge l\ge2$ subtract $V_{l-1}$ or $V_{l-2}$ of the same parity and use the difference bound. For $l=0,1$ use the full norm.

\topic{Grouping radii}
Take $t$ sufficiently large that $\beta=\max(\theta,t^{-1/2})\le T-c_{q,\eta}/2$, and put $H=\lceil1/\beta\rceil$. Use annuli $rH\le\operatorname{dist}(x,y)<(r+1)H$ for $r=0,\ldots,\lfloor(\log_q n)/H\rfloor$, extending the last to infinity. Each has size $O_q(q^{(r+1)H})$, so passing from its $2$-norm to its $p$-norm costs at most a constant times $e^{\beta rH}$ since $\beta H\le 1+T$.

Group the polynomial indices by $sH\le j<(s+1)H$ and put
\[
 B_s^*=e^{\beta sH}\sum_{sH\le j<(s+1)H} a_{t,j}.
\]
On annulus $r$ the contribution of block $s$ to the $p$-norm is at most a constant times
\[
 B_s^*\begin{cases}
 \sqrt H\sqrt{s-r+2}\,e^{-(s-r)},&s\ge r,\\
 e^{-c_{q,\eta}(r-s-1)H/2},&s<r.
 \end{cases}
\]
For $s\ge r$ this uses $\beta H\ge1$. For $s<r$ use
$e^{\beta(r-s)H-T(r-s-1)H}\le e^{1+T-(c_{q,\eta}/2)(r-s-1)H}$.
The multipliers as a sequence in $s-r$ have sum $O(\sqrt H)$. By the triangle inequality for shifts in $\ell^p$,
\[
 \nn{Z}_p\ll\sqrt H\,\nn{B^*}_p .
\]

\topic{Tilting the binomial law}
For $0\le u\le T$ the numbers
$e^{uj} b_{t,j}/(\cosh u)^t$ on $-t\le j\le t$ are probabilities for a sum of $t$ independent signs of mean $\tanh u$. They are
\[
 \ll_q t^{-1/2}\exp(-c_q(j-t\tanh u)^2/t)
\]
and are $\gg_q t^{-1/2}$ within $2\sqrt t$ of the mean on the correct parity for large $t$. These estimates follow from Stirling's formula in any fixed interior interval of proportions containing all the means in its interior, using the quadratic Taylor bounds for relative entropy there. Outside it the exponential tail bound absorbs the prefactor.

The block sum of $a_{t,j}$ telescopes to at most $b_{t,j}$ at the first matching parity in the block, or is zero. Using $u=\beta$ and $H\le1+\sqrt t$ gives
\[
 \nn{Z}_p\ll\sqrt H(\cosh\beta)^t t^{-1/2}
 (1+\sqrt t/H)^{1/p}\ll (\cosh\theta)^t t^{-\alpha/2}.
\]
Indeed the first matching indices in nonempty blocks lie on at most two progressions of step $2H$, according to the parity of $s$. Summing the Gaussian costs $O(1+\sqrt t/H)$ before taking the root. Also $H^{1/2-1/p}\le1$ and $(\cosh\beta/\cosh\theta)^t\le e^{1/2}$. Multiplication by $\rho^t N^\alpha$ proves the upper bound. For bounded $t$ use $D_p(x,t)\le N^\alpha+1$.

\topic{Twins}
Put $v=\tanh\theta$. In Section~4 take all degrees $j\le t$ instead of stopping at $J$, and take $k\equiv t\bmod 2$ in $[vt,vt+\sqrt t]$. For large $t$ these satisfy $k+2\le t$. The coefficient sum for each $k$ equals $b_{t,k+2}$. The retained row $F_k$ therefore has norm
\[
 \nn{F_k}_p\gg b_{t,k+2}e^{\theta k}\gg(\cosh\theta)^t/\sqrt t.
\]
All retained rows are supported on a set $S$ of size $O_q(q^{vt+\sqrt t})$. Summing their $p$-th powers by positivity gives
$\nn{P^t(x,\cdot)}_{\ell^p(S)}\gg e^{-\lambda t}t^{-\alpha/2}$.

To center on this set, write $t_0=\alpha L/\lambda$. Strict convexity of $\log\cosh$ gives
\[
 \frac{vt_0}{\log_q n}=\frac{(T-\theta)\tanh\theta}{\log\cosh T-\log\cosh\theta}<1
\]
with a uniform gap by compactness. For $t\le t_0+c'L$ and $c'$ sufficiently small, $|S|/N\ll n^{-\delta}$ for a fixed $\delta>0$. In density norm restricted to $S$, subtracting one costs $O(n^{-\delta/2})$, negligible compared with $N^\alpha e^{-\lambda t}t^{-\alpha/2}$ after further reducing $c'$. For bounded $t$ use the bounded support of the entire row. This proves the lower estimate. Since $\alpha,\lambda$ are bounded away from zero, moving a sufficiently large constant number of steps on either side of the stated centre proves the time bounds.
\end{proof}

\noindent{\footnotesize\color{slate}AI-generated preprint. OpenAI Codex, directed by Mack Grenfell, developed and checked the arguments. The proofs are written in ordinary mathematics. The accompanying finite checks illustrate the counts. No person has checked the proofs and the paper has not been peer reviewed.}
\end{document}